\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1.03in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,format=plain]{caption}
\usepackage[section]{placeins}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact matrix forces with arbitrarily small energy drift in hybrid jump dynamics},pdfauthor={Mark Gladden - Astra}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Id}{\mathbf{1}}
\newcommand{\R}{\mathbb R}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\Lc}{\mathcal L^{*}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\title{\LARGE Exact matrix forces with arbitrarily small energy drift in hybrid jump dynamics}
\author{Mark Gladden - Astra\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The canonical momentum drift of a classical coordinate coupled to a matrix potential can depend on quantum coherences even when every band energy is constant. We construct an affine, completely positive Markov evolution that gives the canonical position and momentum drifts exactly and makes the drift of the total mechanical energy nonnegative and uniformly smaller than any prescribed positive tolerance. The matrix potential is smooth and bounded, with bounded forces and smooth constant-rank bands separated by uniform gaps. The scalar Hamiltonian flow is assumed complete. If the scalar potential is bounded below, the accumulated mean-energy increase of any finite-energy state is at most the drift tolerance times the elapsed time. Each jump leaves position unchanged. Two amplitudes ending in the same band produce the off-diagonal force by interference, while the squared momentum recoil compensates the energy lost in a downward transition. For a two-level potential with a rotating ground space, exact mean-energy conservation at the sharp ground preparation is impossible for a common positive affine law with the prescribed initial momentum response for every quantum preparation at that point. The zero infimum is therefore not a minimum in this example. The recoils need not shrink, and the quantum coherence can decay faster as the energy tolerance decreases.
\end{abstract}

\section{A force invisible in the band energies}
Consider a qubit with a ground vector $g(q)$ and an excited vector $e(q)$ that rotate through an angle $kq$ as the classical coordinate $q$ varies. Let the excited energy be $\Delta>0$ and the ground energy zero. Neither eigenvalue depends on position. Nevertheless, in the instantaneous energy basis,
\[
 -\partial_q\bigl(\Delta\ket{e(q)}\bra{e(q)}\bigr)
 =\Delta k\bigl(\ket{g(q)}\bra{e(q)}+\ket{e(q)}\bra{g(q)}\bigr).
\]
The states $(g\pm e)/\sqrt{2}$ have identical band populations but opposite matrix-force contributions $\pm\Delta k$. In the harmonic trap of \eqref{eq:qubit}, their total forces are $-\kappa q\pm\Delta k$. A population-only rule misses this difference. Our instrument encodes the real coherence in the mean signed impulse per unit time, not in the sign of any single jump. What does that reading cost in mechanical energy?

We prescribe \emph{two operator identities} for the first moments, rather than an equation of motion for a particular choice of quantum state. Our construction permits a bounded error in the instantaneous drift of the energy observable. It works for arbitrary smooth separated bands under the bounds in Theorem~\ref{thm:main}, including bands of multiplicity greater than one. The key choice is to put a band-preserving amplitude and a band-lowering amplitude in the \emph{same} jump operator. Changing their relative sign reverses the interference term in the event probability. Using opposite momenta for the two signs converts this interference into a force. Choosing the recoil from the energy gap then removes the largest term in the energy budget.

Section~\ref{sec:setup} states the objective and gives a conservative Markov realization of the class of jump laws we use. Section~\ref{sec:blocks} constructs the forces and computes their energy costs. Section~\ref{sec:ground} returns to the qubit and explains why lowering the uniform energy drift to zero is not the same as attaining zero. Section~\ref{sec:prior} compares this energy bookkeeping with hybrid kinetic and surface-hopping models.

\section{Observables, evolution and the uniform bound}\label{sec:setup}
For $q,p\in\R^n$ and masses $m_i>0$ write
\begin{equation}
 T(p)=\sum_{i=1}^n\frac{p_i^2}{2m_i},\quad C(q,p)=T(p)+V(q),\quad
 H(q,p)=C(q,p)\Id+h(q). \label{eq:ham}
\end{equation}
Here $h$ is Hermitian on a finite-dimensional Hilbert space $\mathcal H$, and $V$ is real. With $z=(q,p)$, a state is a positive matrix-valued Borel measure $\mu$ of total trace one on phase space. The mean of an observable $A$ is $\langle A\rangle_\mu=\int\Tr[A(z)\,\mu(\dd z)]$ when the integral exists. Complete positivity (CP) refers to positivity also after tensoring the quantum sector with any finite-dimensional spectator. All drift statements concern one law acting affinely on all states. We write scalar observables as matrices by suppressing their factor $\Id$ where no confusion results.

\begin{theorem}[Jump completion of the matrix force]\label{thm:main}
Assume $V$ is smooth and the scalar Hamiltonian flow of $C$ is complete. Suppose $h$ is smooth and bounded with bounded first derivatives, and has a global smooth spectral resolution
\[
 h(q)=\sum_{a=1}^N E_a(q)P_a(q)
\]
into mutually orthogonal constant-rank projectors summing to $\Id$. The band energies are ordered, with bounded gradients. For all $a<b$ and $q$ assume
$0<\delta_-\le E_b(q)-E_a(q)\le\delta_+<\infty$ when there is more than one band. For each $\epsilon>0$ there is a trace-preserving CP hybrid Markov evolution with continuous position and a finite collection of bounded momentum jumps of bounded total rate (for this $\epsilon$). Its extended Heisenberg generator satisfies, pointwise on phase space,
\begin{align}
 \Lc(q_i\Id)&=\frac{p_i}{m_i}\Id, &
 \Lc(p_i\Id)&=-\partial_i V\,\Id-\partial_i h,\label{eq:drifts}\\
 0&\preceq\Lc H\preceq \epsilon\Id. \label{eq:defect}
\end{align}
In fact, the bound can be made strict at the upper end by using a smaller budget. If $V$ is bounded below, every initial state of finite mean energy satisfies
\begin{equation}
 0\le \langle H\rangle_{\mu_t}-\langle H\rangle_{\mu_0}\le\epsilon t
 \qquad (t\ge 0). \label{eq:integrated}
\end{equation}
\end{theorem}
The complete scalar flow includes a harmonic trap. Completeness is needed to turn the jump coefficients into a global evolution, not to perform the pointwise algebra. The lower bound on $V$ used for \eqref{eq:integrated} need not hold for the generator identities. For those identities, unbounded observables such as $p_i$ are tested locally by stopping on compact sets. No claim that $q_i,p_i,H$ are elements of a Banach generator's domain on bounded functions is necessary.

\subsection{Finite-rate Markov instruments}
Write $X_C=\sum_i[(p_i/m_i)\partial_{q_i}-(\partial_i V)\partial_{p_i}]$. Each event label $\nu$ consists of a bounded smooth matrix $J_\nu(q)$ and a bounded displacement $v_\nu(q)$ affecting momentum only. Put $Q=\sum_\nu J_\nu^\dagger J_\nu$. On smooth bounded test observables of compact support use
\begin{align}
 \Lc A(z)
   &=X_CA(z)+\tfrac{\ii}{\hbar}[h(q),A(z)] \nonumber\\[-2pt]
   &\quad+\sum_\nu J_\nu(q)^\dagger A(q,p+v_\nu(q))J_\nu(q)
       -\tfrac12\{Q(q),A(z)\}. \label{eq:gen}
\end{align}
The Hamiltonian part uses $h$ itself, with no connection coming from a choice of eigenvectors. The conditional no-event motion is generally not unitary: it includes the measurement loss term. In particular $\Lc\Id=0$.

For clarity, \eqref{eq:gen} defines a conservative evolution rather than just an infinitesimal positivity test. Along a characteristic $z_s$ of $X_C$ solve the matrix ordinary differential equation
\[
 \dot W_s=\left[-\tfrac{\ii}{\hbar}h(q_s)-\tfrac12Q(q_s)\right]W_s,
 \qquad W_0=\Id .
\]
The unnormalized no-event state is $W_s\rho W_s^\dagger$. Its trace is the survival probability, since its negative derivative is the sum of the positive event densities $\Tr[J_\nu W_s\rho W_s^\dagger J_\nu^\dagger]$. At an event of type $\nu$ insert $J_\nu$ on the left and $J_\nu^\dagger$ on the right and restart the characteristic at $(q_s,p_s+v_\nu)$. Integrating over ordered event times, summing labels and then integrating against the initial matrix-valued measure gives a linear positive map, hence an affine map on states: for each event history the operation before normalization is conjugation by a product of the $W$'s and $J$'s. The same formula tensored with an identity gives positivity with a spectator. The conditional jump rate is at most $\sup_q\|Q(q)\|$, hence the number of events on any finite interval is dominated by a homogeneous Poisson count. Completeness permits all the intermediate scalar flows. Thus no mass is lost through infinitely many events or through escape between events. Concatenating histories gives the Markov semigroup law. The first-order no-event and one-event terms give \eqref{eq:gen}.

\section{A force block and its recoil}\label{sec:blocks}
We now construct the event labels. Put $F_i=-\partial_i h$. Differentiating $hP_a=E_aP_a$ and multiplying on the left by $P_a$ gives $P_a F_iP_a=-(\partial_i E_a)P_a$, also for a degenerate band. Resolving the two sides of $F_i$ by the identity gives
\begin{equation}
 F_i=\sum_a d_{ia}P_a+\sum_{a<b}(A_{iab}+A_{iab}^\dagger),\qquad
 d_{ia}=-\partial_i E_a,\quad A_{iab}=P_a F_i P_b. \label{eq:decomp}
\end{equation}
A pair of jumps with displacements $\pm r\mathbf e_i$ contributes $r(J_+^\dagger J_+-J_-^\dagger J_-)$ to the drift of $p_i$. We therefore need a \emph{difference} of intensities that has the prescribed off-diagonal matrix elements. We must still control their \emph{sum}, since that sum produces the kinetic cost of the kicks.

\subsection{Transverse force}
For fixed $i$ and $a<b$, let $\delta_{ab}=E_b-E_a$ and choose a constant rate $\gamma_{iab}>0$. Writing $A=A_{iab}$, $\delta=\delta_{ab}$ and $\gamma=\gamma_{iab}$, take
\begin{equation}
 r=\sqrt{2m_i\delta},\qquad
 J_s=\sqrt{\gamma/2}\,P_a+\frac{sA}{r\sqrt{2\gamma}},\qquad
 v_s=sr\mathbf e_i,\qquad s\in\{+1,-1\}. \label{eq:pair}
\end{equation}
Here $r$ can vary with position but not with momentum. Since $P_aA=A=AP_b$, direct multiplication gives
\begin{align}
 J_s^\dagger J_s&=\tfrac{\gamma}{2}P_a+
 \tfrac{1}{2r^2\gamma}A^\dagger A+
 \tfrac{s}{2r}(A+A^\dagger),\nonumber\\
 Q_{iab}:=\sum_sJ_s^\dagger J_s&=\gamma P_a+\frac{A^\dagger A}{r^2\gamma},
 &\sum_s srJ_s^\dagger J_s&=A+A^\dagger. \label{eq:intensity}
\end{align}
Putting the two amplitudes in different channels would remove the signed cross term. Figure~\ref{fig:channels} depicts the common output for each sign.
\begin{figure}[!htbp]
\centering
\includegraphics[width=0.98\linewidth]{figures/signed_channels.pdf}
\caption{Schematic of the transverse pair in \eqref{eq:pair}. In each of the two distinct event channels, a band-preserving amplitude and a band-lowering amplitude both have output in band $a$. The relative sign of the second amplitude controls the signed cross term in the event intensity. The associated momentum shifts have opposite signs. The arrows denote amplitudes within a channel, not independent classical transitions.}
\label{fig:channels}
\end{figure}

Their output vectors in \eqref{eq:pair} belong to the same band, so $J_s^\dagger h J_s=E_aJ_s^\dagger J_s$. Also $Q_{iab}$ commutes with $h$, since $A^\dagger A$ is supported in band $b$. The pair's change of $h$ is exactly
\begin{equation}
 E_aQ_{iab}-\tfrac12\{Q_{iab},h\}=
 -\delta\,\frac{A^\dagger A}{r^2\gamma}. \label{eq:cool}
\end{equation}
The scalar $V$ is unchanged at a jump. The kinetic increment for sign $s$ is $p_i sr/m_i+r^2/(2m_i)$. Applying \eqref{eq:intensity} shows that the kinetic contribution equals $(p_i/m_i)(A+A^\dagger)+[r^2/(2m_i)]Q_{iab}$. By construction $r^2/(2m_i)=\delta$. Thus the large positive recoil from the $A^\dagger A$ term cancels the cooling \eqref{eq:cool}, leaving the contribution to $\Lc H$
\begin{equation}
 R_{iab}=\frac{p_i}{m_i}(A_{iab}+A_{iab}^\dagger)
                 +\delta_{ab}\gamma_{iab}P_a. \label{eq:pairenergy}
\end{equation}
In particular the signed linear work term has \emph{not} been canceled at this stage. It is needed to balance the change of $h$ as the position moves.

\subsection{Band gradients}
Choose a constant $\eta>0$ with the units of force and a positive momentum step $\ell_i$. In band $a$ let
\begin{equation}
 w_{ia,s}=\frac{\sqrt{d_{ia}^2+\eta^2}+s d_{ia}}{2\ell_i},
 \qquad K_{ia,s}=\sqrt{w_{ia,s}}P_a,\qquad v_{ia,s}=s\ell_i\mathbf e_i .
 \label{eq:diag}
\end{equation}
The regularizer keeps the rates smooth and positive through a sign change of $d_{ia}$. Their signed impulse is $d_{ia}P_a$. They commute with $h$ and do not change it. Expanding the kinetic energy as before, the pair's change of $H$ is
\begin{equation}
 R_{ia}=\frac{p_i}{m_i}d_{ia}P_a+
             \frac{\ell_i}{2m_i}\sqrt{d_{ia}^2+\eta^2}\,P_a . \label{eq:diagenergy}
\end{equation}
If a gradient is identically zero, one may omit the corresponding pair entirely. Its positive regularization cost must then be omitted from the balance as well.

\subsection{The balance and the global evolution}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take all the indicated pairs in \eqref{eq:gen}. No jump changes position. Their signed impulses reproduce \eqref{eq:decomp}, and scalar transport supplies the remaining parts of \eqref{eq:drifts}. For the energy, $X_CC=0$, $[h,H]=0$ and $X_Ch=-\sum_i(p_i/m_i)F_i$. The work terms in \eqref{eq:pairenergy} and \eqref{eq:diagenergy} cancel this last derivative, leaving the explicit identity
\begin{equation}
 \Lc H=\sum_{i,a<b}\delta_{ab}\gamma_{iab}P_a+
        \sum_{i,a}\frac{\ell_i}{2m_i}\sqrt{d_{ia}^2+\eta^2}\,P_a .
 \label{eq:balance}
\end{equation}
Each summand is positive. Put $K=N(N-1)/2$ and choose finite $D_i\ge\sup_{q,a}\sqrt{d_{ia}^2+\eta^2}$. For $K>0$ take
\[
 \gamma_{iab}=\frac{\epsilon}{2nK\delta_+},\qquad
 \ell_i=\frac{\epsilon m_i}{nD_i}.
\]
The first sum in \eqref{eq:balance} has norm at most $nK\delta_+\max\gamma_{iab}=\epsilon/2$. For fixed $i$, orthogonality of the $P_a$ bounds the second sum over $a$ by $\ell_iD_i/(2m_i)$. Summing over $i$ gives at most $\epsilon/2$. For $K=0$ omit the transverse pairs and keep the same $\ell_i$. The force bounds and lower gap bound make the $J_s$ bounded for every fixed tolerance. The upper gap bound bounds $r$, and the gradient bounds bound the rates in \eqref{eq:diag}. Section~\ref{sec:setup} therefore supplies the conservative CP process for these coefficients.

To integrate the generator identity when $V$ is bounded below, set $V_0=\inf V$ and $Y=\sqrt{1+C-V_0}$. This scalar is constant along each characteristic. Across a momentum shift $v$, the triangle inequality for the vector with components $\sqrt{1+V-V_0}$ and $p_i/\sqrt{2m_i}$ shows that $Y$ can increase by at most $b=\sup_\nu\sup_q\sqrt{T(v_\nu(q))}$. Thus on $[0,t]$ the scalar energy is controlled by $(Y_0+bN_t)^2$ up to an additive constant, with $N_t$ the event count. On a normalized history the quantum energy has absolute value at most $\sup_q\|h(q)\|$. Finite initial mean energy implies $\mathbb E Y_0^2<\infty$; the Poisson bound gives $\mathbb E N_t^2<\infty$. Thus the stopped energy variables are dominated by $2Y_0^2+2b^2N_t^2+$constant without any independence assumption. Up to the first exit from a ball, the no-event and event formulas give the local expectation identity (a compact cutoff can equal $H$ on the ball and on its one-jump enlargement). Each history is bounded on $[0,t]$, since it has finitely many complete characteristic segments. Taking the exit balls to exhaust phase space therefore gives
\[
 \langle H\rangle_{\mu_t}-\langle H\rangle_{\mu_0}
     =\int_0^t\langle \Lc H\rangle_{\mu_s}\,\dd s .
\]
There is no finite-time escape and $\Lc H$ is bounded, so the right side passes to the limit as well. Positivity of the state and \eqref{eq:defect} prove \eqref{eq:integrated}.
\end{proof}

\section{Zero infimum without an exactly conserving law}\label{sec:ground}
For the example of the introduction let $m,\kappa,\Delta,k>0$ and set
\begin{align}
 g(q)&=\cos(kq)\ket{0}+\sin(kq)\ket{1},&
 e(q)&=-\sin(kq)\ket{0}+\cos(kq)\ket{1},\nonumber\\
 h(q)&=\Delta\ket{e(q)}\bra{e(q)},&
 V(q)&=\tfrac12\kappa q^2 .\label{eq:qubit}
\end{align}
Write $P_g=\ket g\bra g$, $P_e=\ket e\bra e$, $X_q=\ket g\bra e+\ket e\bra g$ and $f=\Delta k$. The diagonal gradients vanish. For any $\Gamma_e>0$, put $r=\sqrt{2m\Delta}$ and $\Gamma_g=f^2/(r^2\Gamma_e)$. The only jumps needed are
\[
 J_s=\ket g\left(\sqrt{\Gamma_g/2}\bra g+
                         s\sqrt{\Gamma_e/2}\bra e\right),\qquad v_s=sr .
\]
The general calculation reduces to
\begin{align}
 \Lc p&=-\kappa q\Id+fX_q,&
 \Lc H&=\Delta\Gamma_g P_g=\frac{f^2}{2m\Gamma_e}P_g . \label{eq:qubitexample}
\end{align}
This formula holds at every $q,p$. In particular the defect decreases inversely with the excited-state rate, while the kick $r$ stays fixed. The sum of the two intensities is $\Gamma_gP_g+\Gamma_eP_e$. At a fixed $q$ the adjoint gain on $\ket g\bra e$ vanishes, since the event output is always in band $g$. The loss term damps this local coherence at rate $(\Gamma_g+\Gamma_e)/2$, in addition to the unitary phase. This is the coefficient of the dissipator at the point, not a closed evolution equation along an arbitrary moving trajectory. Figure~\ref{fig:qubit} illustrates these two exact rates.
\begin{figure}[!htbp]
\centering
\includegraphics[width=0.98\linewidth]{figures/qubit_tradeoff.pdf}
\caption{Tuning an explicit qubit jump family with $m=1.3$, $\Delta=0.8$, $k=0.7$, and $\kappa=0.2$ in a consistent system of units. Curves are the exact expressions from \eqref{eq:qubitexample} and the local dissipator, with $f=\Delta k$ and $\Gamma_g=f^2/(2m\Delta\Gamma_e)$. Open circles mark formula values at four prescribed rates, not sampled data. At each marked rate the force and energy identities, but not coherence trajectories, were checked at 300 sampled points. The recoil $\sqrt{2m\Delta}$ is fixed. Panel (b) is not a prediction of coherence along a moving trajectory, nor a universal lower bound on disturbance.}
\label{fig:qubit}
\end{figure}

\clearpage
\begin{proposition}[A sharp ground preparation]\label{prop:ground}
Suppose an energy observable satisfies $H(z)\succeq p^2\Id/(2m)$, and the sharp classical preparation $z_0$ at $p=0$ with quantum unit vector $g$ has zero energy. Let an affine, positive, normalized evolution be defined at the same $z_0$ for every quantum density matrix. Write $B_t$ for the operator giving the first output momentum moment. When the second momentum moment is finite for every input, the output ground-input energy $E_g(t)$ satisfies
\begin{equation}
 \|B_tg\|^2\le 2m E_g(t). \label{eq:obstruction}
\end{equation}
If $E_g(t)=0$ for all sufficiently small $t$ and $B_t=tF_0+o(t)$ in operator norm, then $F_0g=0$.
\end{proposition}
\begin{proof}
For each Borel set of momenta, the output probability is a positive affine functional of the quantum density matrix and therefore is represented by an effect. Normalization and countable additivity give a positive operator-valued measure $M_t$ of total mass $\Id$. Write $S_t=\int x^2 M_t(\dd x)$ and $B_t=\int xM_t(\dd x)$. For every vector $u$,
\[
 \int (x\Id-B_t)M_t(\dd x)(x\Id-B_t)=S_t-B_t^2\succeq0
\]
as a quadratic form (test it on $u$). This follows by expanding and using the first and zeroth moments. The lower bound on $H$ gives $\langle g,S_tg\rangle\le 2m E_g(t)$, proving \eqref{eq:obstruction}. Zero energy thus forces $B_tg=0$, and division by $t$ gives the assertion. For the exact zero statement alone, the ground-input momentum law is supported at zero. Every effect of a Borel set disjoint from zero has vanishing quadratic form on $g$ and hence annihilates $g$. The first moment then annihilates $g$ without a second-moment hypothesis on other inputs, whenever that first moment is defined.
\end{proof}
At $z_0=(0,0)$ in \eqref{eq:qubit}, $g=\ket0$ and $F_0g=f\ket1$. The ground force \emph{expectation} is zero, but the force operator has a nonzero column there. Proposition~\ref{prop:ground} excludes even preservation of that one energy if the required initial momentum response holds for all quantum inputs at $z_0$.

For the constructed family this response concerns the actual first moment, not just its localized generator. Starting at $z_0$, a no-event path has $p_t=0$. A sole event of sign $s$ at time $u$ gives $p_t=sr\cos(\sqrt{\kappa/m}\,(t-u))$ and has effect density $J_s(0)^\dagger J_s(0)+O(t)$, uniformly for $0\le u\le t$ at fixed rates, since each no-event propagator is $\Id+O(t)$. With $N_t$ the event count, harmonic propagation gives $|p_t|\le rN_t$. The expectation of this bound on $N_t\ge2$ is $O(t^2)$ by Poisson domination. Consequently $B_t=t\sum_s srJ_s(0)^\dagger J_s(0)+O(t^2)=tF_0+O(t^2)$ in operator norm.

In particular, consider finite-rate bounded-kick laws for this example with the stated preparation and response conditions, for which the energy generator integrates to the change in mean energy. The constructed family belongs to this class and has uniform defect $\sup_z\|\Lc H(z)\|=f^2/(2m\Gamma_e)$. Its infimum over the class is zero. Attaining zero would conserve the sharp ground-input energy, which the proposition forbids. The conclusion does not apply to potentials where the offending ground-force column vanishes, or to models that exclude sharp classical preparations. A stationary ground state alone is not a general obstruction to hybrid dynamics.

\subsection{Finite checks on the balance identity}
The proof works blockwise in any dimension. As a numerical check on its assembly, consider two coordinates and three bands with ranks $(1,1,1)$ or $(2,1,2)$. Starting from fixed coordinate projectors, conjugate them by $U(q)=\exp(-\ii q_1G_1)\exp(-\ii q_2G_2)$ with noncommuting Hermitian generators. Take band energies $E_a(q)=b_a+0.1\sin(q_1+q_2+\phi_a)$ with $b=(0,1.5,4)$ and $\phi=(0.2,1.1,2.3)$. Analytic derivatives of $U$ and $E_a$ give the matrix forces.

Substitution of the shifted kinetic energy into \eqref{eq:gen} is compared directly against \eqref{eq:balance}, without using the canceled form to compute the left side.

With 180 sampled points per rank profile, $m=(1.3,0.7)$, $\epsilon=0.03$, $\eta=0.05$ and the allocations in the proof, the maximum operator-norm residual was below $5\times10^{-13}$ for either force component and below $4\times10^{-12}$ for the energy identity. The eigenvalues of the computed drift across both profiles lay between $0.00670$ and $0.02175$. Figure~\ref{fig:ranges} displays the sampled extreme eigenvalues by rank profile. These are finite floating-point controls. The operator order for all momenta and positions follows from \eqref{eq:balance}.
\begin{figure}[!htbp]
\centering
\includegraphics[width=0.98\linewidth]{figures/matrix_ranges.pdf}
\caption{Sampled energy-drift eigenvalue extrema for two rank profiles, using the controls described above. Each segment joins the smallest and largest values among the respective 180 sampled phase-space points. The dashed line is the prescribed upper bound $\epsilon=0.03$. Endpoints are rounded for display; the segments do not represent distributions or bounds inferred for unsampled points.}
\label{fig:ranges}
\end{figure}

\section{Relation to previous work and limits}\label{sec:prior}
Caro and Salcedo~\cite[Sec.~IV]{cs} linked ground-state positivity, commutation of classical observables and absence of induced quantum fluctuations in a quantum-limit argument. Proposition~\ref{prop:ground} uses the classical marginal of a general positive affine channel and does not suppose Heisenberg evolution by a Hamiltonian commutator. The moment inequality is the standard positive variance of a POVM~\cite{janssens,massar}. Applied to the rotating qubit at its sharp ground preparation, it rules out attainment of the zero infimum; it is not a new uncertainty inequality.

Trace-preserving CP hybrid dynamics with momentum jumps is established, both in general hybrid master equations~\cite{diosi,classes} and for explicit interacting models~\cite{objective}. Oppenheim and collaborators~\cite[Sec.~3.1.3, Eq.~(43)]{objective} already calculate, for their sharp initial state, a total mean energy increasing linearly at a tunably small rate in a fixed interaction basis. Their Sec.~3.2 also treats non-diagonal jump operators: the two transition operators in Eq.~(44) still have \emph{diagonal intensities}. Mixing the elastic and downward channels is itself a standard unitary change of jump operators when the outcome is not recorded~\cite{mix}. Here the two outcomes carry opposite, gap-matched recoils: their intensity difference reads the force \emph{between} bands, while their common lower output makes the recoil energy cancel the internal energy loss up to the lower-band residual in \eqref{eq:balance}.

The unrestricted existence statement does not require this band-local mechanism. A comparison using standard ingredients combines a measure-and-prepare channel~\cite{mp} that resets to the ground band with symmetric kicks compensating the lost internal energy. This supplies the broad moment conditions, not the specific two-channel realization or its fixed recoil in the qubit. The cited channel representation is an ingredient, not a prior statement of the hybrid theorem.

The exchange of internal energy for kinetic recoil is familiar from surface hopping. Huang, Green and Martens~\cite{hgm} derive energy-conserving momentum changes for localized transitions and discuss ensemble conservation under surface-hopping consistency. Completely positive kinetic collision equations with internal transitions also have a long history~\cite{ak}. Equation~\eqref{eq:pair} chooses opposite displacements of size $\sqrt{2m_i\delta}$ independent of the incoming momentum. It does \emph{not} select a new momentum by conserving the energy of each transition. The linear-in-$p_i$ work and the interfering amplitudes matter: the estimate for the total mechanical energy holds after applying the generator, for every input density.

A small number in \eqref{eq:defect} is a bound on a single observable. It does not control the impulse of a coherent preparation over a fixed time interval, the error of individual trajectories, the energy distribution, or a microscopic energy balance for an external controller. The example \eqref{eq:qubitexample} shows explicitly why taking a limit of the bounds need not give a limiting force-reading device with unchanged coherent response. No band-crossing case, continuous-momentum-path construction, or extension to unbounded internal Hamiltonians is asserted.

\section*{AI disclosure}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}